\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.02in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={All attainable zero distributions under sublinear differentiation},pdfauthor={requirebuzz}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{All attainable zero distributions under sublinear
differentiation}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For a probability measure on the complex plane, we characterize every
weak limit of the zeros of a prescribed sublinear derivative of monic
polynomials whose zero measures converge to the given measure. The input
requires neither bounded support nor a logarithmic moment. In each
Green-regular component where the input logarithmic potential is locally
constant, one may transfer boundary mass to a positive interior measure,
provided that the sum of the harmonic balayages of the interior measures
is dominated by the input measure. This shared boundary budget is
necessary and sufficient. We prove an exact universality criterion,
compute the maximal attainable atom at any interior point of an eligible
component, and realize every admissible finite trajectory at prescribed
sublinear derivative orders.
\end{abstract}

\subsection{The deterministic inverse
theorem}\label{the-deterministic-inverse-theorem}

For a compactly supported probability \(\lambda\) on the plane use the
subharmonic representative \[
 U_\lambda(z)=\int\log|z-x|\,d\lambda(x).
\] Allow \(-\infty\). Write \(\mu(P)\) for normalized zero counting
measure with multiplicity. Fix \(s\ge1\) and integers \[
 0=k_0(n)<k_1(n)<\cdots<k_s(n)=o(n).
\] Let \(\mu_i\) be compactly supported probabilities. Set
\(U_i=U_{\mu_i}\) and \(V=U_s\).

\textbf{Theorem 1 (deterministic inverse theorem).} There exist
degree-\(n\) monic polynomials \(P_n\) with all roots in a fixed disk
and \[
 \mu(P_n^{(k_i(n))})\Longrightarrow\mu_i\qquad (0\le i\le s)
\] if and only if both conditions hold.

\begin{itemize}
\tightlist
\item
  \(U_0\ge U_1\ge\cdots\ge U_s\) pointwise.
\item
  For every \(i<s\), at every point where \(U_i>V\), the function
  \(U_i\) is constant on a neighborhood of that point.
\end{itemize}

This characterizes arbitrary compactly supported input and critical
point limits for the ordinary first derivative. The same pair criterion
holds at every prescribed positive sublinear order. Any finite list of
consecutive orders is included. No regularity of the measures or of
level boundaries is imposed.

Geometrically each \(U_i\) raises \(V\) to a constant \(c\) on disjoint
bounded components of \(\{V<c\}\), possibly at different heights. The
test is on actual probability potentials. No assertion that arbitrary
pastings are subharmonic is required.

\textbf{Example.} For uniform unit-circle input all possible final
limits are exactly the probabilities on the closed disk with vanishing
positive complex moments. On the exterior the potential is forced to
equal \(\log|z|\) by subharmonic comparison, the maximum principle and
circular means on large circles. Expand at infinity for the moments.
Conversely the moments give equality outside. At \(|z|=1\), use
\(|rz-x|\ge|z-x|\) for \(r>1, |x|\le1\) to obtain \(V(z)\le0\), then
apply the maximum principle in the disk. At any point where \(V<U_0\) in
the interior, \(U_0=0\) locally. Upper semicontinuity gives equality on
the boundary.

\subsection{Necessity and geometry of the strict
sets}\label{necessity-and-geometry-of-the-strict-sets}

Use \(\mathcal D_k P=P^{(k)}/k!\). Derivative zeros stay in the fixed
disk by Gauss--Lucas. The functions \(n^{-1}\log|\mathcal D_{k_i}P_n|\)
converge in \(L^1_{\rm loc}\) to \(U_i\) whenever the zeros converge.
The leading coefficients contribute \(n^{-1}\log\binom n{k_i}=o(1)\),
and the kernel \(\log|z-x|\) is continuous in the pole in local \(L^1\).
For subharmonic functions converging in local \(L^1\) the limsup of
suprema on a compact set is at most the supremum of the limit there.
Apply disk means at converging near-maximizers then shrink the radius.
On open disks the liminf is at least the supremum of the limit by
averaging. Cauchy's estimate on nested disks shrinking to each point
gives the potential ordering. In this argument
\(\mathcal D_b\mathcal D_a=\binom{a+b}a\mathcal D_{a+b}\), with
logarithmic cost \(o(n)\) for the orders used.

If \(V(z_0)<d<U_i(z_0)\), take a closed disk about \(z_0\) with
\(\sup V<d\). By the integral remainder, the Taylor polynomial \(R_n\)
of \(\mathcal D_{k_i}P_n\) through degree \(k_s-k_i-1\) at the center
differs from this derivative on the disk by at most \(\exp(nd+o(n))\).
Its supremum on that disk is exponentially larger. Along a further
subsequence its normalized log supremum tends to \(c>d\). For
polynomials of degree \(o(n)\) their normalized logarithms then tend to
\(c\) in local \(L^1\). Indeed factor out the leading coefficient and
\(\prod\max(1,|x|)\) over their zeros. The remaining logarithmic kernels
have uniformly bounded \(L^1\) norms on each disk and a uniform upper
bound there. Their sums divided by \(n\) have supremum tending to zero
on any positive-radius disk by averaging. Since the normalized logs of
\(R_n\) converge to \(c>d\) in measure, on a set whose complement has
area tending to zero the exponential remainder is smaller than \(R_n\)
by an exponential factor. This proves convergence to \(c\) in measure
for the derivative on the disk. Uniqueness of the known \(L^1\) limit
and the subharmonic representative give \(U_i=c\) throughout the
interior.

If \(U_i(z)=c>V(z)\), let \(O\) be the component of \(\{V<c\}\)
containing \(z\). The subset where \(U_i=c\) is relatively open by local
constancy. It is relatively closed because at a limit point upper
semicontinuity gives \(U_i\ge c>V\), and local constancy applies again.
Thus \(U_i=c\) on \(O\). All strict sets are open and their components
countable. All lie in a fixed disk since outside the supports' common
disk the ordered harmonic functions have identical circular means
\(\log r\). If a strict drop from \(U_{j-1}=c\) to \(U_j\) occurs
anywhere on \(O\), then \(U_j<c\) throughout \(O\) by the strong maximum
principle. Record each such \((j,O)\) once, with height \(c\). These
sets may be nested across distinct \(j\).

\subsection{Inverse construction for compactly supported
probabilities}\label{inverse-construction-for-compactly-supported-probabilities}

The construction uses the last potential for a common interpolation
polynomial. It gives a different Taylor term for each recorded
component. Such a term survives through order \(k_{j-1}\) and vanishes
from the principal term starting at order \(k_j\).

\subsubsection{\texorpdfstring{Finite data at precision
\(\epsilon\)}{Finite data at precision \textbackslash epsilon}}\label{finite-data-at-precision-epsilon}

Fix \(0<\epsilon<1\). For each \(i<s\) and almost every \(z\) with
\(U_i(z)>V(z)\), there is a first \(j>i\) with \(U_j(z)<U_i(z)\). On the
corresponding recorded component \(O\) at level \(j\) the height is
\(c=U_i(z)\) at that point and \(U_{j-1}=c\) throughout. For this \(i\)
we need only the subset with \(U_i=c\). Choose finitely many recorded
components and compact subsets of those subsets on which
\(V<c-8\epsilon\). Arrange that the uncovered area in
\(\{U_i>V+8\epsilon\}\) is at most \(\epsilon\) for each \(i\). This
follows by countability, boundedness and inner regularity of planar
measure. Combine the compact subsets for the same record into
\(K_{j,O}\). Omit empty selections. Convolve \(V\) with a smooth radial
probability kernel of sufficiently small radius to obtain \(V_\delta\).
This is the potential of a smooth bounded compactly supported
probability density. Disk or circle means give \(V_\delta\ge V\) and
monotone convergence down to \(V\) as the radius shrinks for a fixed
scaled kernel. Choose the radius so
\(\|V_\delta-V\|_{L^1(|z|\le1/\epsilon)}<\epsilon\) and
\(V_\delta<c-7\epsilon\) on each selected compact. The latter follows by
a finite open cover or monotonicity and compactness. On \(\partial O\)
we have \(V_\delta\ge V\ge c\). Choose a regular value \(t\) of
\(V_\delta\) in \((c-2\epsilon,c-\epsilon)\) separately for each record.
Put \[
 \Omega=\{V_\delta<t\}\cap O,\qquad \Gamma=\partial\Omega.
\] The closure is compact in \(O\), the boundary is a finite union of
smooth closed curves with boundary orientation, and
\(K_{j,O}\subset\Omega\). This only uses the regular value theorem and
Sard's theorem for the smooth function.

Choose a finitely supported probability \(\lambda\) with potential \(W\)
such that

\begin{itemize}
\tightlist
\item
  its support lies in a fixed disk independent of the precision and
  avoids every contour,
\item
  \(\|W-V\|_{L^1(|z|\le1/\epsilon)}<2\epsilon\) and
  \(W\le V_\delta+\epsilon\) on a fixed disk containing every \(O\),
\item
  \(|W-V_\delta|<\epsilon\) on the finite union of contours.
\end{itemize}

For details, partition a bounded box containing the smoothed support
into mesh-\(h\) squares. Place each square's mass at a point in it at
distance at least \(h^3\) from the contours. The total area of their
\(h^3\)-neighborhood is \(O_\epsilon(h^3)\), smaller than one square for
small \(h\). Weak approximation gives local \(L^1\) convergence and the
uniform one-sided estimate by continuity of \(V_\delta\) and the compact
upper bound in the necessity argument. For an evaluation point on a
contour the squares within distance \(\sqrt h\) have total mass
\(O_\epsilon(h)\), with discrete logarithmic contribution
\(O_\epsilon(h|\log h|)\) and the same bound for the continuous integral
by bounded density. Farther squares cost \(O(\sqrt h)\) by the gradient
estimate. This proves the uniform two-sided assertion.

Let \(G\) be monic of degree \(n\) with the atoms of \(\lambda\) as
roots and multiplicities approximating \(n\) times their masses to
bounded error. For this fixed precision, \(n^{-1}\log|G|\to W\) in local
\(L^1\) and uniformly on the contours. For every \(i\), we have \[
 n^{-1}\log|\mathcal D_{k_i}(G)|\to W
 \quad\text{in local }L^1.                               \tag{5.2}
\] Indeed each of the finitely many multiplicities loses at most
\(k_s=o(n)\), all other zeros stay bounded by Gauss--Lucas and their
total number is \(o(n)\). This high-multiplicity choice removes any need
for random regularization of \(G\).

\subsubsection{Interpolating a term of prescribed
lifetime}\label{interpolating-a-term-of-prescribed-lifetime}

For each selected \((j,O)\) take \(f(z)=B(z)=z^{k_j-1}\). Its divided
derivatives vanish at orders at least \(k_j\). For \(i<j\), \[
 n^{-1}\log|\mathcal D_{k_i} B|\to0
 \quad\text{in local }L^1,                                \tag{5.4}
\] since its degree is \(o(n)\), its coefficients have subexponential
upper bounds and its leading coefficient is between one and \(2^{k_j}\).
This also follows from the low-degree argument of the necessity argument
and the Cauchy coefficient lower bound for its norm on the unit disk.

Define a polynomial of degree at most \(n-1\) by \[
 R_{j,O}(z)=\frac{e^{nc}}{2\pi i}
 \int_\Gamma f(u)\frac{G(u)-G(z)}{(u-z)G(u)}\,du .       \tag{5.5}
\] Off the contour it has the exact form \[
 R_{j,O}(z)=e^{nc}\mathbf1_{\Omega}(z) f(z)+G(z)L(z),
 \qquad
 L(z)=-\frac{e^{nc}}{2\pi i}\int_\Gamma
             \frac{f(u)}{(u-z)G(u)}\,du .
\] On fixed compact sets away from \(\Gamma\) the bound
\(|L|\le e^{3\epsilon n+o(n)}\) follows from \(W\ge c-3\epsilon\) on
\(\Gamma\). On each fixed circle beyond all contours the same bound
holds, and beyond that circle it holds uniformly by the integral
estimate.

To control all background roots, damp the terms by \(e^{-4\epsilon n}\)
and put \[
 Q=G+e^{-4\epsilon n}\sum_{(j,O)}\theta_{j,O} R_{j,O},
 \qquad|\theta_{j,O}|=1.                                 \tag{5.6}
\] This is monic of degree \(n\). Beyond a single disk independent of
\(\epsilon\), all contours and roots of \(G\) lie inside, and
\(Q/G=1+O_\epsilon(e^{-\epsilon n+o(n)})\) uniformly. Take \(n\) large
at each fixed precision. Thus all zeros stay in one bounded disk for
every choice of phases. The damping prevents a large leading-coefficient
cancellation at infinity.

\subsubsection{Estimates for the entire list of
derivatives}\label{estimates-for-the-entire-list-of-derivatives}

Consider the maximum of the moduli of the separate summands of
\(\mathcal D_{k_i}(Q)\), including the base \(\mathcal D_{k_i}(G)\) and
omitting the phases. Call its logarithm divided by \(n\) \(M_{i,n}\).
Along every subsequence we may pass to a further subsequence where (5.2)
and all the finitely many (5.4) hold almost everywhere. The next
estimates hold at almost every point on this subsequence. Ignore the
contours themselves.

\begin{itemize}
\tightlist
\item
  The base has exponent \(W\). Every differentiated remainder
  \(e^{-4\epsilon n}\mathcal D_{k_i}(G L)\) has upper exponent at most
  \(W-\epsilon\), by Cauchy estimates on small fixed disks, the compact
  upper estimate in the necessity argument, then shrinking to the
  evaluation point.
\item
  Inside \(\Omega\) and at \(i<j\), the main term
  \(e^{n(c-4\epsilon)}\mathcal D_{k_i}B\) has exponent \(c-4\epsilon\)
  by (5.4). Here \(U_i\ge U_{j-1}=c\).
\item
  At \(i\ge j\) the polynomial \(B\) vanishes after differentiation on
  the interior. Outside \(\Omega\) there is only the remainder term, at
  any order.
\end{itemize}

Consequently \(\limsup M_{i,n}\le\max(W,U_i)\) and
\(\liminf M_{i,n}\ge W\). On each compact chosen for \(i\) in the
finite-data step the lower bound improves to \(U_i-4\epsilon\), since
\(W\le V_\delta+\epsilon<c-6\epsilon\) there, so the main term in that
summand dominates its remainder strictly. Where \(U_i-V\le8\epsilon\)
the base already gives a lower bound \(U_i-8\epsilon-|W-V|\).

\textbf{Avoiding cancellation.} At fixed precision all summands before
phases are bounded above in normalized log on every fixed disk,
uniformly for large \(n\). This follows from (5.5), using the divided
difference of \(G\) on the contour, the bounded roots and Cauchy
estimates for derivatives. The negative parts of \(M_{i,n}\) are
uniformly integrable on bounded disks by (5.2), since the maximum
includes the base. The preceding subsequence estimates thus give
convergence in measure toward the targets in the following precise
sense. On any fixed disk inside \(|z|\le1/\epsilon\), \[
 \limsup_{n\to\infty}
 \operatorname{area}\{|M_{i,n}-U_i|>10\sqrt\epsilon\}
 \le \epsilon+2\sqrt\epsilon.                            \tag{5.7}
\] Indeed discard the uncovered set of area at most \(\epsilon\) and
\(\{|W-V|>\sqrt\epsilon\}\) of area at most \(2\sqrt\epsilon\). If the
estimate failed, apply the same subsequence argument to the offending
indices. The slack in \(10\sqrt\epsilon\) gives the estimate by bounded
convergence for indicators on the remaining disk.

Choose a sequence of precisions decreasing to zero and make the switches
sufficiently late so that the root bound and (5.7) with an additional
\(\sqrt\epsilon\) hold on the disk of radius \(1/\epsilon\) at each
stage, for every \(i\). The resulting \(M_{i,n}\) tend to \(U_i\) in
local measure .

Give every summand, including the base, an independent uniform phase,
and divide the sum by the base phase to recover (5.6). At each \(z\)
where the maximum is positive, condition on all phases except one
attaining the maximum. For \(t>0\) the chance that the modulus of the
sum is below \(e^{-t}\) times this maximum is at most \(C e^{-t}\) by
the arc length bound on a circle. The exceptional common zeros form a
null set. Integrate on bounded disks with \(t=n\eta\), then use
summability for each positive rational \(\eta\) and each integer-radius
disk. Almost surely the normalized logs of the sums differ from
\(M_{i,n}\) by at most \(\eta\) on the lower side outside sets of area
tending to zero. On the upper side ensure at the diagonal switches that
the log number of terms divided by \(n\) tends to zero. Fix one sequence
of phases with these properties.

The resulting normalized logs converge to \(U_i\) in local measure
simultaneously. All zeros are bounded and the leading coefficients have
logarithms \(o(n)\), so compactness of zero measures and local \(L^1\)
continuity of the kernel upgrade convergence in measure to local \(L^1\)
convergence. Applying \(\Delta/(2\pi)\) and using \((n-k_i)/n\to1\)
proves the claimed weak convergence. This completes the inverse
construction.

\subsection{Removing the support and moment
restrictions}\label{removing-the-support-and-moment-restrictions}

For any probability \(\lambda\) on \(\mathbb C\) define \[
 u_\lambda(z)=\int\log\frac{|z-x|}{\max(1,|x|)}\,d\lambda(x).
\] This normalized potential is locally integrable even for laws without
a logarithmic moment. Its circular mean at radius one is zero.

\textbf{Theorem 2 (unrestricted inverse theorem).} Drop the uniform root
bound on \(P_n\) and all support and moment assumptions on the target
probabilities. Theorem 1 remains valid with the following modification.
Test for the existence of finite constants \(b_0=0,b_1,\ldots,b_s\) such
that \(U_i=u_{\mu_i}+b_i\) satisfy the stated conditions. The constants,
when possible, are unique and given by \[
 b_i=\lim_{r\to\infty}\left(
 \frac{1}{2\pi r}\int_{|z|=r} u_{\mu_0}(z)\,|dz|-
 \frac{1}{2\pi r}\int_{|z|=r} u_{\mu_i}(z)\,|dz|
 \right).
\] For compactly supported laws this is exactly the ordinary potential
test up to a common constant. Outlying zeros of vanishing relative mass
give no additional limits in that case.

\textbf{Necessity.} Divide the input and all divided derivatives by the
same scalar, the product of \(\max(1,|x|)\) over the input roots. Its
normalized log effect on the input leaves the limit \(u_{\mu_0}\) by the
fact that the normalized logarithmic kernel depends continuously on its
pole in local \(L^1\), extends by zero at infinity, and is locally
bounded in \(L^1\). For each prescribed derivative the normalized log is
the sum of a sequence converging to \(u_{\mu_i}\) in local \(L^1\) and a
scalar. The factor \((n-k_i)/n\) in the normalized-kernel term tends to
one. Cauchy estimates bound these scalars above. None can tend to
\(-\infty\) on a subsequence. Otherwise the derivative would be
exponentially smaller than any fixed rate on every compact disk, since
the normalized kernels are uniformly bounded above on that disk. The
Taylor argument of the necessity argument on each disk would make
\(u_{\mu_0}\) constant on the plane, contrary to its nonzero Laplacian.
Extract limits of all finitely many scalars along a subsequence. The
proof of the necessity argument gives ordering and local constancy
without any support assumption.

Let \(m_u(r)\) denote the circular mean of such a potential plus its
constant. For each \(U_i\), \[
 0\le\max_{|z|=r} U_i(z)-m_{U_i}(r)
 \le\int\log\!\left(1+\frac{\min(r,|x|)}{\max(r,|x|)}\right)d\mu_i(x)
 \longrightarrow0
\] by the circle mean identity and dominated convergence. At a maximum
point of \(U_0\) on a large circle, \(U_0\) cannot be locally constant.
Local constancy would give an interior point of the disk with that same
value, hence an interior maximum by the subharmonic maximum principle on
the closed disk. Constancy on the disk would contradict its positive
\(\mu_0\) mass. Hence \(U_0=V\) at that maximum by the strict-set
condition. All the maxima coincide and the means differ by \(o(1)\).
This proves uniqueness, giving convergence of the scalars on the full
sequence.

\textbf{Boundedness of the individual components.} For \(r\ge1\) the
mean of \(u_\lambda\) is \(\int\log^+(r/\max(1,|x|))\,d\lambda(x)\) and
grows as \((1+o(1))\log r\). The deficit of the minimum below the mean
is bounded above by \[
 \int\log\frac{\max(r,|x|)}{|r-|x||}\,d\lambda(x).
\] Its average over \(R\le r\le2R\) tends to zero. Indeed after scaling,
the integral over \(1\le t\le2\) of \(\log(\max(t,p)/|t-p|)\) is
uniformly bounded in \(p\ge0\) by integrability of the logarithmic
singularity for \(p\le4\) and a constant for \(p>4\). It tends to zero
for \(p=|x|/R\to0\). Use Tonelli and dominated convergence. There are
thus arbitrarily large circles on which the minimum tends to infinity.
Each connected component of \(\{V<c\}\) is bounded, since its radii form
an interval.

\textbf{Sufficiency.} At a fixed precision perform the compact selection
of the finite-data step only on \(|z|\le1/\epsilon\). The finitely many
corresponding \emph{whole} components are bounded, so the same contour
argument applies. The smooth radial convolution \(V_\delta\) is still an
additive constant plus the normalized potential of the smoothed
probability. This follows by integrating the kernels, since shifting
\(x\) a bounded distance changes \(\log^+|x|\) by a uniformly bounded
amount. On a disk containing the selected domains and the precision
disk, approximate it uniformly by a constant plus the ordinary potential
of a smooth compactly supported probability. For example cut the
smoothed measure off smoothly beyond a large radius and put the missing
mass in a smooth farther annulus. The normalized kernels of this entire
tail tend uniformly to zero there. Then convert the compactly supported
normalized integral to ordinary form by subtracting a constant. The
approximation error may be arbitrarily small relative to \(\epsilon\)
before discretization. Thus \(W\) in the finite-data step can be taken
to be a real constant \(\gamma\) plus a finite-atom probability
potential with the same displayed tolerances (use strict inequalities in
the preliminary approximation).

Use \(G=e^{n\gamma}\) times the monic polynomial of the finite-data
step. Formula (5.5) is unchanged by this scaling of \(G\), and the
estimates for \(L\) use precisely the scaled values. For fixed precision
(5.2) holds with the new \(W\). Make the same construction and diagonal
choice as in the compact case without requiring a common root disk. Keep
\(Q\) with its current leading scalar until after computing the
normalized logs. For each derivative convergence in local measure
implies local \(L^1\) convergence here. In fact the normalized-kernel
portion of every subsequence has a further \(L^1_{\rm loc}\) limit by
weak compactness of measures on the Riemann sphere, with kernel zero at
infinity. The remaining scalar cannot diverge since the target is finite
almost everywhere. Hence every such further limit has the prescribed
representative. The limiting Riesz measures have mass one, so vague
convergence and convergence of masses imply weak convergence. Divide out
the leading coefficient at the end, which changes no zeros. This proves
the unrestricted inverse theorem.

\subsection{Tightness of the
derivative zeros}\label{tightness}

Given any subsequence of
derivative measures, extract a weak limit on the Riemann sphere and let
its finite-plane part be \(\lambda\). The normalized kernel still
converges in local \(L^1\), now to \(u_\lambda\) with the same
definition for finite positive measures. The scalar noncollapse argument
above uses only the input probability, and still gives a finite limiting
scalar after subselection. Ordering and local constancy give equality of
the circular maxima for all sufficiently large radii. For a finite
positive measure the mean divided by \(\log r\) tends to its
finite-plane mass, by the circle mean formula and dominated convergence.
The same is true of the maximum by the uniform bound on its excess over
the mean. Hence \(\lambda(\mathbb C)=1\). This excludes loss of mass for
every subsequence.

\subsection{Classification by harmonic
measure}\label{classification-by-harmonic-measure}

The pair criterion can be inverted once more so that no candidate output
potential has to be guessed. This section concerns deterministic
polynomials and a single order \(1\le k_n=o(n)\), including the first
derivative. The input \(\mu\) is any probability on \(\mathbb C\). No
boundedness of the preparation is required.

Let \(U=u_\mu\) be the normalized potential of the unrestricted inverse
theorem. Let \(\mathcal F\) be the connected components of the open set
on which \(U\) is locally constant. Each \(D\in\mathcal F\) is bounded
by the minimum-on-circles argument of the unrestricted inverse theorem
applied to \(U\), and \(\mu(D)=0\). Keep only those components for which
the positive Green function \(g_D(z,a)\) tends to zero at \textbf{every}
boundary point, for one and hence every pole \(a\in D\). Denote this
collection by \(\mathcal R\). We use the convention
\(g_D(z,a)\sim-\log|z-a|\) at the pole, with bounded difference, and
extend it by zero outside the domain. Write \(\omega_{D,a}\) for
boundary harmonic measure at \(a\) and define \[
 \operatorname{Bal}_D\rho=\int_D\omega_{D,a}\,d\rho(a).
\]

\textbf{Theorem 3 (all attainable laws and exact universality test).}
The set of possible weak limits at order \(k_n\) over all degree-\(n\)
polynomials whose input zero measures tend to \(\mu\) is exactly \[
 \boxed{\displaystyle
 \nu=\mu-\sum_{D\in\mathcal R}\operatorname{Bal}_D\rho_D
           +\sum_{D\in\mathcal R}\rho_D,\qquad
 \sum_{D\in\mathcal R}\operatorname{Bal}_D\rho_D\le\mu .}
                                                               \tag{8.1}
\] Here \(\rho_D\) is any positive finite measure on \(D\), zero
allowed. The sums converge in total variation, and the parameters are
uniquely recovered as \(\rho_D=\nu|_D\). If \(\mu\) has compact support,
all these laws can also be realized with uniformly bounded input roots.

In particular \textbf{every preparation gives the input law after
differentiation if and only if} there is no triple \(D\in\mathcal R\),
\(a\in D\), \(\eta>0\) with \[
                      \mu\ge\eta\,\omega_{D,a}.              \tag{8.2}
\] If universality fails, it already fails for an output obtained by
replacing some boundary mass by a single point mass. The largest
possible output mass at a specified \(a\in D\in\mathcal R\) is exactly
\(\sup\{\eta\ge0:\eta\,\omega_{D,a}\le\mu\}\). The domain condition in
(8.2) matters. Mere overlap with harmonic measure on an arbitrary curve
does not suffice.

\subsubsection{Contact comparison and Green
functions}\label{contact-comparison-and-green-functions}

We give details to cover non-smooth boundaries. Denote distributional
\(\Delta/(2\pi)\) by \(\mathcal L\).

\textbf{Contact inequality.} If \(u\ge v\) are subharmonic, neither
identically minus infinity on the region under consideration, then on
any Borel subset of \(\{u=v>-\infty\}\) the measure \(\mathcal L u\)
dominates \(\mathcal L v\). Here is a proof. First assume \(u\) finite
everywhere. Smooth both by a nonnegative radial mollifier of radius
\(\delta\) and set \(w_\delta=u_\delta-v_\delta\ge0\). Take a smooth
decreasing cutoff \(\chi\) equal to one at zero and zero from one
onwards, with \(0\le\chi\le1\) on the nonnegative axis. The primitive of
\(\chi(t/\epsilon)\) starting at zero is concave and bounded by
\(\epsilon\) there. The chain rule and integration by parts against
\(\phi\ge0\) smooth and compactly supported give \[
 \int \phi\chi(w_\delta/\epsilon)\mathcal L w_\delta
 \ge -\epsilon\int|\mathcal L\phi|.
\] As \(\delta\downarrow0\) move the mollifier on the measures onto the
test factor. At a point where both values are finite the average
absolute oscillation from the point value on disks tends to zero for
each function, by upper semicontinuity and the submean inequality. Thus
the averaged test factor tends to \(\phi\chi((u-v)/\epsilon)\) there.
Explicitly a double averaging kernel is bounded by \(C/\delta^2\) on the
disk of radius \(2\delta\). Where \(v=-\infty\), \(v_\delta\) tends
uniformly to \(-\infty\) within distance \(\delta\) of the point, while
\(u_\delta\) converges in the stated mean sense to a finite number, so
the average tends to zero. Dominated convergence locally for the two
measures, followed by \(\epsilon\downarrow0\), proves the claim. For
general \(u\) replace it by \(\max(u,-M)\). On any compact subset of the
finite contact set intersected with \(\{u\ge-l\}\) the inequality holds
for \(M>l\). The measures converge vaguely as \(M\to\infty\) by local
\(L^1\) convergence and the compact-set limsup bound passes the
domination to the limit. Use inner regularity then \(l\to\infty\).

\textbf{Green functions and sweeping.} One can use a smooth connected
exhaustion \(D_l\Subset D\) of any bounded domain, eventually containing
any fixed compact of \(D\). Such exhaustions follow by connecting
finitely many inner compact pieces by paths and taking a smooth
intermediate neighborhood. The ordinary Green functions of these smooth
domains extended by zero increase to \(g_D\) by comparison, bounded by
the Green function of a larger disk. Green's formula on the smooth
domains gives \[
 \mathcal L g_D(\cdot,a)=\omega_{D,a}-\delta_a             \tag{8.3}
\] in distributions. Indeed the positive probability boundary terms
converge by local integrability of the dominating disk kernel, and the
limit is a probability supported on \(\partial D\) by exhaustion. This
also defines the harmonic measures being used. Testing against
continuous nonnegative boundary data extended to the enclosing disk
shows that their integrals vary harmonically with the pole, by
convergence of bounded harmonic functions on compact subsets. The
smooth-domain identities use just the classical Dirichlet problem and
Green's formula. Symmetry and Harnack comparison pass from the smooth
domains to the limit. In particular on a compact subset \(K\Subset D\) a
positive harmonic function is bounded below by a fixed positive multiple
of its value at any fixed \(a\in D\), by a finite chain of overlapping
disks. The same comparison applies to \(g_D(z,x)\) as a function of
\(x\in K\) when \(z\) approaches the boundary, taking the chain within a
compact subdomain that excludes \(z\).

If \(\rho\) is a finite positive measure supported on \(K\Subset D\),
write \(G_D\rho=\int g_D(\cdot,x)\,d\rho(x)\). The functions are locally
integrable by the disk bound. For a positive superharmonic \(w\) on
\(D\) with \(-\mathcal Lw\ge\rho\), one has \(G_D\rho\le w\) there. On
each smooth exhaustion domain enclosing \(K\), subtract its Green
potential from \(w\) and apply the superharmonic minimum principle with
nonnegative boundary lower limits. Equivalently use the superharmonic
representative of the difference and recover the inequality by disk
means. Increase the domains to obtain the assertion.

\subsubsection{Necessity}\label{necessity}

Let \(V\) be the output potential with the additive normalization fixed
by the unrestricted inverse theorem. The strict set \(\{U>V\}\) is a
union of whole components \(D\) of \(\mathcal F\), since on each \(D\)
we have \(V\le c=U|_D\) and equality anywhere implies equality
throughout. At every boundary point of any such active \(D\), \[
 V=U\ge c>-\infty.
\] Indeed local constancy of \(U\) would place a boundary point in the
same open component, and the inequality follows by upper semicontinuity.

For each active \(D\), \(\nu(D)>0\). Otherwise \(V\) is harmonic there.
Paste \(c\) on \(D\) and leave \(V\) unchanged elsewhere to obtain a
subharmonic function \(\widehat V\). The boundary inequality verifies
the pasting rule, or follows directly by the submean test at the
boundary and upper semicontinuity. On the boundary the contact
inequality gives \(\mathcal L\widehat V\ge\mathcal L V\). The two
measures agree off the boundary and the difference has total mass zero
since \(\widehat V-V\) is compactly supported. Thus this difference of
functions is harmonic with compact support and vanishes. The subharmonic
representatives are equal everywhere, a contradiction.

Choose \(K\Subset D\) compact with \(\rho=\nu|_K\) of positive mass.
Then \(G_D\rho\le c-V\) in \(D\). The distribution \(V+G_D\rho\) has
positive Laplacian measure \(\nu-\rho+\operatorname{Bal}_D\rho\) by
(8.3). Its subharmonic representative \(W\) therefore satisfies
\(V\le W\le U\) everywhere: take pointwise limits of disk means in the
almost-everywhere inequalities. At every boundary point \(b\) the two
bounds coincide and are finite. Consequently disk means of \(G_D\rho\)
at \(b\) tend to zero. Harnack comparison in the pole from the
Green-function preliminaries implies the same for \(g_D(\cdot,a)\) at
each \(b\), for any fixed \(a\in D\). Off its pole the extended Green
function has a subharmonic representative by (8.3). This representative
is zero at \(b\) by the disk means, and agrees with the usual function
in \(D\) away from \(a\). Upper semicontinuity and positivity therefore
imply the full interior limit zero at \(b\). This proves
\(D\in\mathcal R\) even when the initial domain had no assumed boundary
regularity.

For any finite list of active domains and compact restrictions as above,
add all those Green potentials to \(V\). Their domains are disjoint. The
new representative still lies between \(V\) and \(U\), and has finite
contact with \(U\) at every boundary of the list. No boundary of a
component is inside another component: a neighborhood inside that other
component is disjoint from the first. The contact inequality gives, on
the union of the listed boundaries, \[
 \mu\ge\nu+\sum_D\operatorname{Bal}_D(\nu|_{K_D}).
\] In particular the sum of the swept measures alone is dominated
globally by \(\mu\). Increase the compacts and then the list to obtain
the required domination, including in the presence of shared boundary
pieces.

Finally on one active \(D\) increase the compacts to \(D\) and let
\(W_D\) be the subharmonic representative of \(V+G_D(\nu|_D)\).
Existence and local \(L^1\) convergence follow from
\(V\le V+G_D(\nu|_{K})\le U\) almost everywhere and monotone
convergence. It is harmonic in \(D\), is bounded above there by \(c\),
and equals \(V\) at the boundary by the same sandwich. The pasting
argument above applied to \(W_D\) forces \(W_D=c\) in \(D\). Thus the
sum of all the added potentials is \(U-V\) almost everywhere, by
disjointness and equality off the active domains. The partial sums are
locally dominated by the integrable difference. Apply (8.3) to get
(8.1), taking zero parameters on inactive components.

\subsubsection{Sufficiency, uniqueness and
universality}\label{sufficiency-uniqueness-and-universality}

First use finitely many \(\rho_D\) supported on compact subsets of their
respective \(D\). For \(a\) in such a compact set the Green functions
tend to zero uniformly in \(a\) at each boundary point by Harnack
comparison. The function \(V=U-\sum G_D\rho_D\) inside the domains and
\(U\) elsewhere is the subharmonic representative of its distribution.
Indeed (8.3) and the domination assumption give a positive Laplacian,
the interior representatives are the indicated logarithmic potentials
plus harmonic functions, and the boundary means agree with \(U\) by the
uniform limit. The strict-set condition holds by construction. This
\(V\) is the normalized probability potential of the proposed \(\nu\) up
to a constant. For a direct check, the difference \(\nu-\mu\) has
compact support and zero total mass. Its ordinary logarithmic integral
tends to zero at infinity and has the same Laplacian as the compactly
supported change from \(U\). The difference is entire harmonic and tends
to zero, hence vanishes. The unrestricted inverse theorem now gives the
desired preparation.

For the full sums, increase the finite lists and compact restrictions.
Sweeping preserves mass so the total error in the output measures is
bounded in total variation by twice the omitted mass, tending to zero.
Use a diagonal sequence of the resulting preparations in a metric for
weak convergence, choosing each switch late enough to approximate both
target laws. When the input is compactly supported all flat components
lie inside a common disk. The compact construction gives a root bound independent of
the list, taking an enclosing disk larger than all the contours and the
smoothed output supports and choosing the switches late enough. This
proves the bounded version too. The disjoint interiors, their zero
\(\mu\) masses and the boundary support of the swept measures give
uniqueness of the parameters.

If \(\rho_D\) is nonzero, it charges some compact subset of \(D\).
Harnack comparison applied to the integrals of all nonnegative
continuous boundary data yields
\(\operatorname{Bal}_D\rho_D\ge\eta\omega_{D,a}\) for some \(\eta>0\).
Conversely a single \(\rho_D=\eta\delta_a\) realizes a change whenever
(8.2) holds. More precisely any output atom at \(a\) already costs its
mass times \(\omega_{D,a}\) by positivity, proving the maximal atom
formula. The tightness argument above excludes loss of mass for
subsequences, so the uniqueness of the admissible law implies
convergence for every preparation. This proves the classification
theorem.

\textbf{A sharp example separating a sufficient condition from the exact
test.} Write \(\sigma_r\) for normalized angular measure on \(|z|=r\).
For \(0\le p<1\) take \[
 \mu_p=p\sigma_1+(1-p)\sum_{j\ge1}2^{-j}\sigma_{1+1/j}.
\] The only flat component is the open unit disk. The radial potential
is constant there and strictly increases beyond radius one, by the
formula \(\log\max(r,R)\) for the potential of \(\sigma_R\) at radius
\(r\). The boundary budget is exactly \(p\sigma_1\). At \(p=0\) every
sequence is stable under every positive sublinear order despite an open
flat disk and a positive harmonic-measure component on every listed
circle. At \(p>0\) the largest possible output atom at \(a\) with
\(|a|<1\) is \[
                    p\,\frac{1-|a|}{1+|a|}.
\] This follows from (8.2) and the maximum of the elementary Poisson
kernel \((1-|a|^2)/|e^{it}-a|^2\). The input-only criterion strictly
enlarges the sufficient harmonic-measure singularity condition for
sublinear differentiation, leaving both positive fractions and heat flow
outside the claim.

\subsubsection{Finite trajectories and simple
zeros}\label{finite-trajectories-and-simple-zeros}

In the deterministic problem one may equivalently impose the one-step
condition on every consecutive pair. In one direction apply the two-law
necessity to each pair of derivatives. For the other direction choose
the additive constants successively so the normalized potential order
and local constancy hold at each consecutive pair, using the
common-circle-maximum normalization of the unrestricted inverse theorem.
At \(z\) with \(U_i(z)>U_s(z)\) find the first drop
\(U_{j-1}(z)>U_j(z)\) after \(i\). Then \(U_{j-1}\) is constant, say
\(c\), on a disk about \(z\). If \(U_{j-2}(z)=c\) and \(j-2\ge i\), it
too equals \(c\) throughout the disk. Otherwise a value \(d>c\)
somewhere would have an open and relatively closed level set there by
the local constancy condition and upper semicontinuity, which is
impossible. Iterate backwards to \(i\). Thus every finite trajectory
admitted by repeated use of (8.1) occurs for a single sequence at the
prescribed orders. For compactly supported input, each step has the
ordinary potential normalization since all changes take place within the
common support disk.

The deterministic realizations can be required to have simple zeros
simultaneously in the input and all its nonconstant derivatives. For
each degree separately, the finitely many discriminant conditions define
proper algebraic subsets of the monic coefficient space, since a
polynomial with distinct real roots has simple roots at every derivative
order by interlacing. Perturb within their dense complement so that all
the finitely many root multisets change by less than \(1/n\) in matching
distance, by continuity of roots with multiplicities at fixed degree.
This preserves all the limits. It does not assert that roots lie on the
exact support of a given limit at each finite degree.

\subsection{Relation to earlier work}\label{relation-to-earlier-work}

Henriksen, Petersen and Uhre distinguish flat and nonflat complementary
domains in their analysis of polynomial families centering on a compact
set \href{https://arxiv.org/abs/2312.14519}{arXiv:2312.14519v2}.
Chandler treats harmonic-measure singularity, heat flow and macroscopic
derivatives \href{https://hexagonmath.org/2612.02246v1}{Hexagon
2612.02246v1}. Zhu studies independent identically distributed roots
\href{https://arxiv.org/abs/2609.15984}{arXiv:2609.15984}. Here the
preparation is unrestricted and deterministic. The results classify all
attainable limits and finite trajectories; they do not cover
positive-fraction differentiation, heat flow, or prescribed random
factors.

AI tools used: ChatGPT

\end{document}